\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Exponential T-count hardness and stabilizer rank from syndrome decoding},pdfauthor={Yan Ru Pei},pdfkeywords={Clifford+T circuits, strong simulation, stabilizer rank, magic states, syndrome decoding, fine-grained complexity, exponential time hypothesis}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\SD}{\mathrm{SD}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\braket}[2]{\langle#1|#2\rangle}
\newcommand{\wt}[1]{|#1|}
\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\CZ}{\mathrm{CZ}}

\title{Exponential $T$-count hardness and stabilizer rank\\from syndrome decoding}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 6, 2026}

\begin{document}
\maketitle

\begin{abstract}
Lower bounds of the form $2^{\Omega(t)}$ on the strong classical simulation of Clifford+$T$ circuits with $t$ $T$
gates, and exponential lower bounds on efficiently computable stabilizer decompositions of the magic state
$\ket{T}^{\otimes t}$, have been derived from the Exponential Time Hypothesis (ETH). Two manuscripts of
October 2026 claim deterministic subexponential algorithms for $\#k$-SAT, which would refute ETH. Under one of these
claims, Tulsyan showed that the witness circuits of the ETH-based bounds, which use $O(t)$ Clifford gates, are
simulated exactly in time $2^{O(t/\sqrt{\log t})}$, and recorded $2^{\Omega(t)}$ hardness with unboundedly many
Clifford gates as open. We give an unconditional reduction showing that such hardness follows from the exponential
hardness of syndrome decoding of binary linear codes, a standard assumption of code-based cryptography that does not
depend on ETH. Syndrome decoding at length $N$ reduces, with $N+1$ adaptive queries, to deciding whether
$\bra{0}U\ket{0}\neq1$ for Clifford+$T$ circuits $U$ with $8N+O(\log N)$ $T$ gates and $O(N^2)$ gates. The Clifford
gates prepare a coset of the code in superposition, and the $T$ gates pay only for a Hamming-weight test built from
relative-phase Toffoli gates. Consequently, a strong simulator running in time $2^{\alpha t}\poly(g)$ on circuits
with $g$ gates yields a decoder running in time $2^{8\alpha N+o(N)}$. If decoding requires circuits of size
$2^{\delta N}$ at every length $N$, then $\chi(\ket{T}^{\otimes t})\ge2^{(\delta/16)t-O(\log t)}$ for all large $t$.
Together with Tulsyan's conditional bound, this indicates that the density of the Clifford part, not the $T$-count
alone, governs the fine-grained complexity of simulating Clifford+$T$ circuits.
\end{abstract}

\section{Introduction}

A Clifford+$T$ circuit consists of Clifford gates, which are efficiently simulable by the Gottesman--Knill theorem,
and $t$ non-Clifford $T=\mathrm{diag}(1,e^{i\pi/4})$ gates. The best known exact strong simulators compute an
amplitude $\bra{0}U\ket{0}$ in time $2^{\beta t}\poly(g)$, where $g$ is the total number of gates. They use
stabilizer decompositions of the magic state $\ket{T}^{\otimes t}$, with
$\ket{T}=(\ket0+e^{i\pi/4}\ket1)/\sqrt2$. The exponent $\beta$ is bounded by the stabilizer rank:
$\beta\le\log_2(3)/4\approx0.396$ \cite{BG16,BBCCGH19,QPG21,LR26}. Whether $\beta$ can be taken arbitrarily small is
the question of whether the stabilizer rank $\chi_t:=\chi(\ket{T}^{\otimes t})$ is $2^{o(t)}$. Unconditional lower
bounds are far from exponential. The best are quadratic: $\Omega(t^2/\log t)$ for the approximate rank
\cite{MT23,SL26}, which also bounds the exact rank from below. Peleg, Shpilka and Volk proved the earlier exact bound
$\Omega(t)$ \cite{PSV22}.

The evidence that $\beta>0$ has been fine-grained and has rested on the Exponential Time Hypothesis \cite{IP99}.
\begin{itemize}
\item Huang, Newman and Szegedy \cite[Theorem~1]{HNS19} and Morimae and Tamaki \cite[Theorems~6 and~7]{MT19} encode
  $\#3$-SAT into Clifford+$T$ amplitudes with $t=\Theta(m)$ $T$ gates for $m$ clauses. Under ETH, strong simulation
  in time $2^{o(t)}$ is therefore impossible.
\item Morimae and Tamaki \cite[Theorem~12]{MT19} deduce, under ETH, that stabilizer decompositions computable in
  polynomial time have $2^{\Omega(t)}$ terms.
\end{itemize}
In October 2026, OpenAI \cite{OAI26} and Anthropic \cite{ANT26} posted manuscripts claiming deterministic algorithms
that count the satisfying assignments of a $k$-CNF in subexponential time; both claims are under review. Assuming
one of them, Tulsyan \cite{Tul26} showed that every Clifford+$T$ circuit with $G$ two-qubit gates has its
amplitudes computed exactly in time $2^{O(G/\sqrt{\log G})}$. The witness circuits above have $O(t)$ gates, so they
are simulated in time $2^{o(t)}$. Tulsyan's table of fine-grained supremacy statements \cite[\S6]{Tul26} records the
remaining question as open:
\begin{quote}
``$2^{\Omega(t)}$ $T$-count hardness with unboundedly many Cliffords; $\chi(\ket{T}^{\otimes t})=2^{\Omega(t)}$.
Status: open. ETH support gone.''
\end{quote}

\paragraph{Results.} We show that both statements follow from the exponential hardness of \emph{syndrome
decoding}. This is the problem of finding an error of prescribed weight in a coset of a binary linear code, which is
NP-complete \cite{BMvT78}. Its exponential hardness for random codes underlies code-based cryptography, and the best
known algorithms take time $2^{cN}$, with $c>0$, for codes of length $N$ at constant rate and constant relative error
weight \cite{BJMM12}. The assumption is independent of ETH. Moreover, the counting algorithms of
\cite{OAI26,ANT26} exploit sparsity, while the parity checks of random codes are dense. The evident encodings of decoding into $k$-CNF therefore have $\Omega(N^2)$ variables, and those algorithms give
nothing subexponential for it. Sparsity is what they need: assuming \cite{OAI26}, codes with sparse parity checks
can be decoded in subexponential time \cite{Bha26}, so the hypothesis concerns dense codes.

Write $\SD(N,k,w)$ for the problem: given $H\in\F_2^{(N-k)\times N}$, $s\in\F_2^{N-k}$ and $w$, output
$e\in\F_2^N$ with $He=s$ and $\wt e=w$, or report that none exists. For a circuit $U$ on $q$ qubits, write
$\mathrm{AMP}(U)$ for the question ``is $\bra{0^q}U\ket{0^q}\neq1$?''. Put
\[
 A(N):=N+\lceil\log_2(N+1)\rceil-1,\qquad t_N:=8A(N)\le8N+8\log_2(N+1).
\]

\begin{theorem}[Decoding reduces to Clifford+$T$ amplitudes]\label{thm:reduction}
There is a deterministic polynomial-time oracle algorithm that, on an instance of $\SD(N,k,w)$, makes at most $N+1$
adaptive queries $\mathrm{AMP}(U)$ and outputs a correct answer whenever every query is answered correctly. Every
queried $U$ is a Clifford+$T$ circuit on $O(N)$ qubits with exactly $t_N$ $T$ and $T^\dagger$ gates and at most
$2N^2+O(N)$ gates. The same holds when each query is answered from an estimate $\tilde a$ of
$\bra{0^q}U\ket{0^q}$ with additive error less than $2^{-q}$, by answering ``yes'' exactly when
$|\tilde a-1|>2^{-q}$.
\end{theorem}

A \emph{strong simulator} with time bound $T(t,g)$ is an algorithm that, given any Clifford+$T$ circuit with $t$ $T$
and $T^\dagger$ gates and $g$ gates in total, outputs $\bra{0^q}U\ket{0^q}$ to additive error less than $2^{-q}$ in
time at most $T(t,g)$.

\begin{corollary}\label{cor:simulation}
If a strong simulator has time bound $T(t,g)$ nondecreasing in both arguments, then $\SD(N,k,w)$ is solvable in
time $(N+1)\,T(t_N,2N^2+O(N))+\poly(N)$ for all $k,w$. In particular, suppose some $\delta>0$ and parameters
$k(N),w(N)$ are such that every algorithm for $\SD(N,k(N),w(N))$ takes time more than $2^{\delta N}$ for infinitely
many $N$. Then no strong simulator has time bound $2^{\alpha t}\poly(g)$ with $\alpha<\delta/8$.
\end{corollary}

\begin{theorem}[Exponential stabilizer rank]\label{thm:rank}
If $\chi_{t_N}\le2^{f(N)}$, then for all $k,w$ the problem $\SD(N,k,w)$ is solved by Boolean circuits of size
$2^{2f(N)}\poly(N)$. Consequently, suppose some $\delta>0$ and parameters $k(N),w(N)$ are such that, for all large
$N$, no Boolean circuit of size $2^{\delta N}$ solves $\SD(N,k(N),w(N))$. Then
\[
 \chi(\ket{T}^{\otimes t})\ \ge\ 2^{(\delta/16)\,t-O(\log t)}\qquad\text{for all large }t.
\]
If the hardness is assumed only for infinitely many $N$, the bound holds for infinitely many $t$.
\end{theorem}

The hypothesis of Theorem~\ref{thm:rank} is the exponential, non-uniform, almost-everywhere form of the
worst-case decoding assumption. It is implied by the corresponding average-case assumption for random codes at
constant rate with a planted error of constant relative weight below the Gilbert--Varshamov bound, where the
solution is unique except with probability $2^{-\Omega(N)}$. The polynomial-security form of that assumption does
not suffice.

\paragraph{The idea.} The amplitude of a circuit of the form
$H^{\otimes k}\,\bigl(\text{phase oracle for }f\bigr)\,H^{\otimes k}$ is $2^{-k}\sum_x(-1)^{f(x)}$. Two observations
make this cheap in $T$ gates for decoding.
\begin{itemize}
\item The coset $\{e:He=s\}$ is the image of an affine map $x\mapsto Gx+c$. CNOT and $X$ gates compute it, so
  placing the coset in uniform superposition is free of $T$ gates, however dense $G$ is.
\item The only nonlinear predicate needed is $[\wt y=w]$. It has a circuit with at most $N+O(\log N)$ AND gates. A
  relative-phase Toffoli gate computes each AND with 4 $T$ gates \cite{Mas16}, and its phases cancel between
  computation and uncomputation.
\end{itemize}
So the $T$-count is linear in $N$, while the number of Clifford gates is $\Theta(N^2)$ for a generic code. This is
exactly the regime that the ETH-based witnesses, with $O(t)$ gates, did not reach, and that the conditional
subexponential algorithm of \cite{Tul26} does not cover (\S\ref{sec:discussion}). The stabilizer-rank bound follows by the advice argument of Mehraban and Tahmasbi \cite[Theorem~1.6]{MT23}.
Gadgetization turns each query into $\chi$ exact Clifford amplitudes, given a decomposition of
$\ket T^{\otimes t}$ with $\chi$ terms, stored as advice. They used this argument in the polynomial regime: a
polynomial exact rank would give polynomial-size circuits for the permanent. Their instances have $T$-count
polynomial in the instance size, so that argument cannot give an exponential bound. The instances of
Theorem~\ref{thm:reduction}, whose $T$-count is linear, can.

Theorems~\ref{thm:reduction} and~\ref{thm:rank} are unconditional reductions. Their conclusions depend only on the
decoding hypothesis, not on the correctness of \cite{OAI26,ANT26}. Section~\ref{sec:reduction} proves
Theorem~\ref{thm:reduction} and Corollary~\ref{cor:simulation}, Section~\ref{sec:rank} proves
Theorem~\ref{thm:rank}, and Section~\ref{sec:discussion} discusses the role of Clifford density and what remains open.

\section{The reduction}\label{sec:reduction}

Throughout, the gate set is $\{H,S,S^\dagger,X,Z,\CNOT,\CZ,T,T^\dagger\}$. The $T$-count of a circuit is its number
of $T$ and $T^\dagger$ gates. A unitary is \emph{monomial} if it maps each computational basis state to a
unit-modulus multiple of a computational basis state.

\begin{lemma}[Weight test]\label{lem:weight}
For all $N\ge1$ and $0\le w\le N$, a Boolean circuit over $\{\wedge,\oplus,\neg\}$ with $O(N)$ gates, of which at most
$A(N)$ are AND gates, computes $f_{N,w}(y)=[\wt y=w]$ for $y\in\{0,1\}^N$. It is constructible in time $\poly(N)$.
\end{lemma}

\begin{proof}
\emph{Computing the weight.} Place the $N$ input bits in column $0$ and process columns $i=0,1,2,\dots$ in order.
While column $i$ holds at least three bits $a,b,c$, apply a full adder: replace them by
$a\oplus b\oplus c$ in column $i$ and by the carry $((a\oplus c)\wedge(b\oplus c))\oplus c$ in column $i+1$. This
uses one AND. If column $i$ then holds two bits $a,b$, apply a half adder: $a\oplus b$ in column $i$, $a\wedge b$ in
column $i+1$. Afterwards column $i$ holds one bit, and we move to column $i+1$.

The process ends with one bit in each of $L=\lceil\log_2(N+1)\rceil$ columns. These bits are the binary digits of
$\wt y$, because every step preserves $\sum_i2^i\cdot(\text{sum of the bits in column }i)$. A full adder lowers the
total number of bits by one, and a half adder leaves it unchanged. So there are $N-L$ full adders and at most $L$ half
adders, at most $N$ ANDs in all.

\emph{Comparing with $w$.} Test equality of the $L$ output bits with the binary digits of $w$ by an AND of $L$
literals, using $L-1$ further ANDs. The total is at most $N+L-1=A(N)$, and the circuit has $O(N)$ gates.
\end{proof}

\begin{remark}
Boyar and Peralta \cite{BP05} show that $N-\wt{N}_2$ multiplications are necessary and sufficient to compute the
Hamming weight of $N$ bits, where $\wt{N}_2$ is the number of ones in the binary expansion of $N$. Using their circuit
lowers the AND count, but not by more than $O(\log N)$.
\end{remark}

\begin{lemma}[Monomial evaluation]\label{lem:monomial}
Let $F$ be a circuit over $\{\wedge,\oplus,\neg\}$ with $m$ gates, $a$ of them AND gates, on input $y\in\{0,1\}^N$.
There is a monomial Clifford+$T$ circuit $V_F$ with $4a$ $T$ and $T^\dagger$ gates and $O(m)$ gates, on $N+m$ qubits,
with
\[
 V_F\ket{y}\ket{0^m}=\varphi(y)\,\ket{y}\ket{\tilde F(y)},\qquad|\varphi(y)|=1,
\]
where $\tilde F(y)\in\{0,1\}^m$ lists the values of all gates of $F$ on $y$.
\end{lemma}

\begin{proof}
Give each gate a fresh ancilla in state $\ket0$ and process the gates in order:
\begin{itemize}
\item $z=u\oplus v$ is computed by $\CNOT_{u\to z}\CNOT_{v\to z}$;
\item $z=\neg u$ is computed by $\CNOT_{u\to z}$ followed by $X_z$;
\item $z=u\wedge v$ is computed by a relative-phase Toffoli gate with controls $u,v$ and target $z$. This is a
  unitary $D\cdot\mathrm{TOF}$, with $D$ diagonal in the computational basis, implementable with 4 $T$ and
  $T^\dagger$ gates and Clifford gates \cite{Mas16}.
\end{itemize}
Every gate used is monomial, and a product of monomial unitaries is monomial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
\emph{Linear algebra.} Given $(H,s,w)$, Gaussian elimination either shows that $He=s$ has no solution, in which case
we output ``none'' without queries, or returns $c$ with $Hc=s$ and a matrix $G\in\F_2^{N\times k'}$ whose columns
form a basis of $\ker H$. Then $x\mapsto Gx+c$ is a bijection from $\F_2^{k'}$ onto the coset $c+\ker H$, and
$k'\le N$.

\emph{The query circuit.} Let $F$ be the circuit of Lemma~\ref{lem:weight}, with output wire $o$, and let $V_F$ be as
in Lemma~\ref{lem:monomial}. Let $E_{G,c}$ map $\ket x\ket{0^N}\mapsto\ket x\ket{Gx+c}$ using at most $Nk'$ CNOT
gates and at most $N$ $X$ gates. Set $V:=V_F\,E_{G,c}$, acting on $x$, $y$ and the ancillas, and
\[
 U_{G,c,w}:=(H^{\otimes k'}\otimes I)\,V^\dagger Z_oV\,(H^{\otimes k'}\otimes I).
\]
Since $V$ is monomial, $V\ket{x,0,0}=\varphi\,\ket{x,y,\tilde F(y)}$ with $y=Gx+c$. Therefore
$V^\dagger Z_oV\ket{x,0,0}=\bar\varphi\,(-1)^{f_{N,w}(y)}\varphi\,\ket{x,0,0}=(-1)^{f_{N,w}(Gx+c)}\ket{x,0,0}$, and
\begin{equation}\label{eq:amp}
 \bra{0}U_{G,c,w}\ket{0}=2^{-k'}\sum_{x\in\F_2^{k'}}(-1)^{f_{N,w}(Gx+c)}=1-2^{1-k'}M_w,
\end{equation}
where $M_w$ is the number of $e\in c+\ker H$ with $\wt e=w$. The $T$-count is $8a\le8A(N)$, with $4a$ in $V$ and as
many in $V^\dagger$. We pad it to exactly $t_N$ with $T$ gates on an extra qubit in state $\ket0$, which
$T$ fixes. The circuit has at most $2Nk'+O(N)\le2N^2+O(N)$ gates on $O(N)$ qubits.

\emph{Decision with errors.} If $M_w=0$, the amplitude is $1$ and any estimate satisfies $|\tilde a-1|<2^{-q}$. If
$M_w\ge1$, then $|\bra0U\ket0-1|\ge2^{1-k'}\ge2^{1-q}$, since $q\ge k'$. Hence
$|\tilde a-1|>2^{1-q}-2^{-q}=2^{-q}$.

\emph{Search.} By \eqref{eq:amp}, $\mathrm{AMP}(U_{G,c,w})$ answers whether a solution exists. If the first query
is negative, output ``none''. Otherwise, for $j=1,\dots,N$ in turn, append the unit row $e_j^{\mathsf T}$ with target
$0$ to the current system, recompute $(G,c)$ and query, treating an inconsistent system as a negative answer. If the
answer is positive, keep the row with target $0$; otherwise use target $1$. Each step preserves the existence of
a solution, and after $N$ steps the system determines $e$. This makes $N+1$ queries in all, each on an instance with
the same $N$ and hence the same bounds on $T$-count and size.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:simulation}]
Run the algorithm of Theorem~\ref{thm:reduction}, answering each query with the simulator and the stated threshold
rule. If the simulator runs in time $2^{\alpha t}\poly(g)$, decoding takes time
$2^{8\alpha N+O(\log N)}\poly(N)$. For $8\alpha<\delta$ this is below $2^{\delta N}$ for all large $N$.
\end{proof}

\begin{remark}
With the standard Toffoli gate, which uses 7 $T$ gates \cite[Lemma~8]{HNS19}, the same proof gives $T$-count
$14A(N)$ and the threshold $\delta/14$. A randomized simulator with bounded error needs $O(\log N)$ repetitions per
query, and then the decoding hypothesis must hold against randomized algorithms.
\end{remark}

\section{Exponential stabilizer rank}\label{sec:rank}

The argument of this section follows Mehraban and Tahmasbi \cite[Theorem~1.6]{MT23}. Their steps are
gadgetization, linear independence of a minimal decomposition, and a finite description of the coefficients as
advice. They bounded the precision of the coefficients through the Gram matrix in the polynomial regime. Here
the coefficients are described exactly, with explicit bit sizes, because the decomposition may now have
exponentially many terms.

\begin{lemma}[Gadgetization]\label{lem:gadget}
For every Clifford+$T$ circuit $U$ on $q$ qubits with $T$-count $t$ there is a Clifford circuit $W$ on $q+t$ qubits,
computable in polynomial time from $U$, with
\[
 \bra{0^q}U\ket{0^q}=2^{t/2}\,\bra{0^{q+t}}W\bigl(\ket{0^q}\otimes\ket T^{\otimes t}\bigr).
\]
\end{lemma}

\begin{proof}
Write $T^\dagger=S^\dagger T$. For a one-qubit state $\ket\psi$,
$(I\otimes\bra0)\,\CNOT\,(\ket\psi\ket T)=T\ket\psi/\sqrt2$. Replace the $j$th $T$ gate, acting on wire $u$, by
$\CNOT_{u\to a_j}$ with a fresh ancilla $a_j$ in state $\ket T$, and project $a_j$ onto $\bra0$. The ancilla is not
touched again, so all projections can be deferred to the end.
\end{proof}

\begin{lemma}[Exact stabilizer amplitudes]\label{lem:stab}
\begin{enumerate}
\item[\emph{(i)}] Every $t$-qubit stabilizer state equals $e^{i\theta}C\ket{0^t}$ for some $\theta$ and some circuit
  $C$ over $\{H,S,\CNOT\}$ with $O(t^2)$ gates \cite{AG04}.
\item[\emph{(ii)}] For a Clifford circuit $C$ on $n$ qubits with $m$ gates and $x\in\{0,1\}^n$, the amplitude
  $\bra xC\ket{0^n}$ can be computed exactly, including its phase, in time $\poly(n,m)$. One way is the CH-form of
  \cite[\S4.1]{BBCCGH19}, which ``includes information about the global phase of a state'', updated in time
  $O(n^2)$ per gate and evaluated in time $O(n^2)$.
\item[\emph{(iii)}] For $C$ over $\{H,S,S^\dagger,X,Z,\CNOT,\CZ\}$, every amplitude $\bra xC\ket0$ lies in
  $\{0\}\cup\{\pm1,\pm i\}\cdot2^{-r/2}$ for some integer $r\ge0$.
\end{enumerate}
\end{lemma}

Part (iii) holds because each of $S^\dagger=S^3$, $Z=S^2$, $X=HS^2H$ and
$\CZ=(I\otimes H)\CNOT(I\otimes H)$ is an exact product of $H$, $S$ and CNOT. Moreover, $H$ contributes
$\pm2^{-1/2}$, $S$ contributes $i$, CNOT permutes, and all nonzero amplitudes of a stabilizer state have equal
modulus. Exact phases matter below, because the terms of a stabilizer
decomposition add coherently. Inner-product algorithms that normalize the global phase away therefore do not suffice.

Let $\omega=e^{i\pi/4}$. We use the ring $\Z[\omega]$ with basis $1,\omega,\omega^2,\omega^3$, which contains $i$ and
$\sqrt2=\omega-\omega^3$, and its four embeddings $\sigma_k:\omega\mapsto\omega^k$ for $k\in\{1,3,5,7\}$. For
$\alpha=\sum_{m=0}^3a_m\omega^m$,
\begin{equation}\label{eq:coords}
 a_m=\tfrac14\sum_{k\in\{1,3,5,7\}}\sigma_k(\alpha)\,\omega^{-km},\qquad\text{so}\qquad
 |a_m|\le\max_k|\sigma_k(\alpha)|,
\end{equation}
because $\sum_k\omega^{kj}=4[j=0]$ for $-3\le j\le3$. Each $\sigma_k$ maps $\pm i$ to $\pm i$ and $\sqrt2$ to
$\pm\sqrt2$, so it preserves the modulus of every number in $\{\pm1,\pm i\}\cdot2^{-r/2}$.

\begin{lemma}[Finite advice]\label{lem:advice}
Let $\ket T^{\otimes t}=\sum_{j=1}^{\chi}c_j\ket{\sigma_j}$ with $\chi=\chi_t$. There are circuits $C_j$ over
$\{H,S,\CNOT\}$ with $O(t^2)$ gates and elements $D,D_1,\dots,D_\chi\in\Z[\omega]$ whose coordinates have
$O(\chi(t+\log\chi))$ bits, with $D\ne0$ and
\[
 \ket T^{\otimes t}=\sum_{j=1}^\chi\frac{D_j}{D}\,C_j\ket{0^t}.
\]
\end{lemma}

\begin{proof}
By minimality the $\ket{\sigma_j}$ are linearly independent. Absorb global phases into the coefficients, so that
$\ket{\sigma_j}=C_j\ket{0^t}$ with $C_j$ as in Lemma~\ref{lem:stab}(i). Choose basis strings $z_1,\dots,z_\chi$ for
which $M=(\braket{z_a}{\sigma_j})_{a,j}$ is invertible, and put $v_a=\braket{z_a}{T^{\otimes t}}=\omega^{\wt{z_a}}2^{-t/2}$.
Then $c=M^{-1}v$, and by Cramer's rule $c_j=\det M_j/\det M$, where $M_j$ is $M$ with column $j$ replaced by $v$.

By Lemma~\ref{lem:stab}(iii), the entries of $2^{t/2}M$ and $2^{t/2}v$ lie in $\Z[\omega]$. Under every $\sigma_k$
they have modulus at most $2^{t/2}$. Put $D:=\det(2^{t/2}M)$ and $D_j:=\det(2^{t/2}M_j)$. The factors
$2^{t\chi/2}$ cancel, so $c_j=D_j/D$. Hadamard's inequality, applied to each
$\sigma_k(2^{t/2}M)$ and $\sigma_k(2^{t/2}M_j)$, bounds $|\sigma_k(D)|$ and $|\sigma_k(D_j)|$ by
$(\sqrt\chi\,2^{t/2})^\chi$. By \eqref{eq:coords} every coordinate is bounded by the same quantity.
\end{proof}

Lemma~\ref{lem:advice} records that each coefficient has a description of $O(\chi(t+\log\chi))$ bits. A bound on the coordinates, not only on the modulus, is needed here,
since a nonzero element of $\Z[\omega]$ can have tiny modulus and large coordinates; for example
$(\sqrt2-1)^{20}\approx2.4\cdot10^{-8}$.

\begin{lemma}[Monotonicity]\label{lem:mono}
$\chi_t\le\chi_{t+1}$ for all $t$.
\end{lemma}

\begin{proof}
Apply $I^{\otimes t}\otimes\bra0$ to a decomposition of $\ket T^{\otimes(t+1)}$. It maps $\ket T^{\otimes(t+1)}$ to
$\ket T^{\otimes t}/\sqrt2$, and maps each stabilizer state to $0$ or to a stabilizer state multiplied by $1$ or
$2^{-1/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
\emph{From a small rank to small decoding circuits.} Fix $N$ and let $\chi=\chi_{t_N}\le2^{f(N)}$. Hard-wire the data
of Lemma~\ref{lem:advice} for $t=t_N$ as advice; it has $O(\chi t_N^2+\chi^2(t_N+\log\chi))$ bits. On an instance
of $\SD(N,k,w)$, run the algorithm of Theorem~\ref{thm:reduction}. Every query circuit $U$ has $T$-count exactly
$t_N$. By Lemma~\ref{lem:gadget},
\[
 \bra0U\ket0=2^{t_N/2}\sum_{j=1}^\chi\frac{D_j}{D}\,\beta_j,\qquad
 \beta_j:=\bra{0^{q+t_N}}W(I\otimes C_j)\ket{0^{q+t_N}}.
\]
Each $\beta_j$ is an exact Clifford amplitude in $\{0\}\cup\{\pm1,\pm i\}2^{-r/2}$, computed in time $\poly(N)$ by
Lemma~\ref{lem:stab}(ii). The test $\bra0U\ket0=1$ is the identity $2^{t_N/2}\sum_jD_j\beta_j=D$ between elements of
$\Z[\omega][1/\sqrt2]$. Multiplying by $\beta_j$ only permutes coordinates, flips signs and rescales by
powers of $\sqrt2$, so the test costs $O(\chi^2(t_N+\log\chi))\poly(N)$ bit operations. Over the $N+1$ queries, the
resulting Boolean circuit has size $\chi^2\poly(N)\le2^{2f(N)}\poly(N)$.

\emph{The lower bound.} Suppose no circuit of size $2^{\delta N}$ solves $\SD(N,k(N),w(N))$ for large $N$. Then
$2f(N)+O(\log N)\ge\delta N$, so $\log_2\chi_{t_N}\ge(\delta/2)N-O(\log N)\ge(\delta/16)t_N-O(\log t_N)$, using
$t_N\le8N+8\log_2(N+1)$. For general large $t$, let $N$ be maximal with $t_N\le t$. Since
$A(N+1)-A(N)\le2$, we have $t-t_N<t_{N+1}-t_N\le16$. By Lemma~\ref{lem:mono}, $\chi_t\ge\chi_{t_N}$, which gives the
bound for all large $t$. Under hardness for infinitely many $N$, the same argument applies at those $N$.
\end{proof}

\section{Clifford density and what remains open}\label{sec:discussion}

\paragraph{Sparse versus dense Clifford parts.} Suppose the Boolean tensor-contraction theorem of \cite{OAI26} holds,
or the internal results of \cite{ANT26} that \cite{Tul26} imports. Then every Clifford+$T$ circuit with $g$ gates has
its amplitudes computed exactly in time $2^{O(g/\sqrt{\log g})}$ \cite[Theorems~1.1 and~1.2]{Tul26}, which is
$2^{o(t)}$ whenever $g=O(t)$. Theorem~\ref{thm:reduction} produces circuits with $t=\Theta(N)$ and
$g=O(N^2)$, and $g=\Theta(N^2)$ for generic codes. For these that bound gives only $2^{O(N^2/\sqrt{\log N})}$, so
the two statements are consistent.

Under both hypotheses, then, the exponent of strong simulation in the $T$-count depends on how many Clifford gates
accompany the $T$ gates:
\begin{itemize}
\item subexponential in $t$ when $g=O(t)$;
\item exponential in $t$, assuming exponential decoding hardness, for some families with $g=O(t^2)$.
\end{itemize}
The $T$-count alone does not determine the fine-grained complexity. In the reduction, the Clifford gates carry the
dense linear algebra of decoding, which the sparsity-based counting algorithms cannot exploit.

\paragraph{The intermediate regime.} The gate count of the query circuits is that of the encoder $x\mapsto Gx$, plus
$O(N)$. If a code family has encoders computable by XOR circuits of size $s(N)$, the same reduction gives circuits
with $g=O(s(N)+N)$ and $t=O(N)$. In the search step the fixed coordinates $e_j=b_j$ are then added to the predicate,
at the cost of at most $N$ further ANDs, instead of re-encoding the shortened code. Thus exponential decoding hardness
for codes with encoders of size $N(\log N)^{O(1)}$ would give $2^{\Omega(t)}$ hardness already at
$g=t(\log t)^{O(1)}$. Quasi-cyclic codes, whose encoders are multiplications by a fixed binary polynomial, are natural
candidates, though code-based schemes use them at lower error weights. Whether such hardness holds, and what happens
for $t\sqrt{\log t}\lesssim g\lesssim t(\log t)^{O(1)}$, is open.

\paragraph{Scope.} Theorems~\ref{thm:reduction} and~\ref{thm:rank} concern strong simulation at exponentially small
precision and the exact stabilizer rank. They give nothing for weak simulation (sampling) or for the approximate
stabilizer rank, which governs approximate simulators \cite{BBCCGH19}. Since syndrome decoding lies in NP, the usual
routes to sampling hardness through nondeterministic or Stockmeyer-type arguments become vacuous for it. Lower
bounds for weak simulation in terms of the $T$-count with many Clifford gates would need a hypothesis of a different
kind.

\paragraph{Acknowledgements.} Parts of this work, including the search of the literature and independent checks of
the proofs, were carried out with the assistance of Claude (Anthropic). The author takes full responsibility for the
content.

\end{document}